\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=1.02in,bottom=1.05in,
            headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathpazo}

\usepackage{microtype,booktabs,enumitem,tikz,fancyhdr,xcolor}
\usetikzlibrary{calc}
\definecolor{ink}{HTML}{172F3C}
\definecolor{teal}{HTML}{00675F}
\definecolor{redclay}{HTML}{A14119}
\definecolor{quiet}{HTML}{425964}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
            bookmarksopen=true,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Vyacheslav Krushkal},pdftitle={A sharp bound for planar chromatic polynomials at phi + 3},
 pdfsubject={The Birkhoff--Lewis bound, stacked triangulations and treewidth}}
\setlist{nosep,leftmargin=1.65em,itemsep=3pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\ph}{\varphi}
\newcommand{\ind}{\mathcal I}

\newcommand{\1}{\boldsymbol{1}}

\tikzset{edge/.style={line width=.72pt,draw=ink,line cap=round,line join=round},
         site/.style={circle,fill=ink,draw=white,line width=.4pt,inner sep=2pt},
         ident/.style={line width=1.2pt,teal,densely dashed,line cap=round}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A sharp bound for planar chromatic polynomials at $\boldsymbol{\ph+3}$\par}
\vspace{10pt}
{\large Vyacheslav Krushkal\par}
\vspace{5pt}
{\small December 2026\par}
\end{center}
\begin{abstract}
In 1930 Birkhoff gave a sharp lower bound for the number of colourings
of a planar map with five or more colours available. The bound holds
for the chromatic polynomial at every real argument at least five.
Whether it extends to the interval between four and five is a
longstanding problem. We prove it at $\ph+3=4.618\ldots$,
where $\ph$ is the golden ratio, and characterize the graphs
attaining equality. For $n\ge3$ vertices the minimum grows by a factor of $\ph$ with each additional vertex. Positivity alone follows from Tutte's
golden identity by singling out one colour. To obtain the sharp
bound we apply this idea to a nonplanar graph formed by adding
a vertex.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $P_G$ denote the chromatic polynomial of a finite graph $G$.
For each integer $q\ge5$, Birkhoff \cite[p.~83, (1), and p.~91]{B30}
proved a sharp lower bound on the number of ways to colour a map
with $q$ colours.
For a simple planar graph $G$ on $n\ge3$ vertices, the real-variable
form of his bound \cite[\S5]{DKM} is
\begin{equation}\label{eq:BL}
 P_G(q)\ \ge\ q(q-1)(q-2)(q-3)^{n-3}
 \qquad(q\ge5).
\end{equation}
The quantitative Birkhoff--Lewis conjecture \cite{BL,DKM} asks
whether \eqref{eq:BL} holds for every real $q\ge4$.
At $q=4$ this is equivalent to the four-colour theorem \cite{RSch},
by completing $G$ to a triangulation and permuting the colours of a triangle.

Even strict positivity on $(4,5)$ has been a longstanding open problem.
In September 2026 Dong \cite[\S3.7]{DongC} still recorded $4$ as the only
settled point in $[4,5)$. See also \cite{DongF,BJackson,PT,RoyleMO}.
To the best of our knowledge, the first progress on the conjecture
for all loopless planar graphs in $(4,5)$ is due to Morrison
\cite{Morrison}, who proved positivity for $q\ge5-\epsilon$ with an
explicit $\epsilon>0$. The proof below is independent of Morrison's
theorem and of the four-colour theorem.

Put $\ph=(1+\sqrt5)/2$, $x=\ph+3$, $y=\ph+2$ and $z=\ph+1$.
The proof of positivity at $x$ is short. Tutte's golden identity
and completion give $P_H(y)>0$ for every loopless planar graph $H$
\cite{PT,Tutte70}. For any graph $G$, grouping colourings by the
set receiving one distinguished colour gives
\begin{equation}\label{eq:shift}
 P_G(q+1)=\sum_{I\in\ind(G)}P_{G-I}(q),
\end{equation}
where $\ind(G)$ is the family of independent vertex sets, including
the empty set. The identity holds for positive integers $q$, hence
polynomially. If $G$ is loopless and planar, so is every $G-I$.
At $q=y$, keeping just the empty set gives $P_G(x)\ge P_G(y)>0$.

\begin{theorem}\label{th:sharp}
For every simple planar graph $G$ on $n\ge3$ vertices,
\begin{equation}\label{eq:sharp}
 P_G(x)\ \ge\ x(x-1)(x-2)\,\ph^{n-3},
\end{equation}
where $x=\ph+3=(7+\sqrt5)/2$. Equality holds if and only if $G$ is
a stacked triangulation.
\end{theorem}

Since $x-3=\ph$, \eqref{eq:sharp} is exactly the conjectured
bound \eqref{eq:BL} at $x$.
A \emph{stacked triangulation} is obtained from a triangle by
repeatedly inserting a vertex into a triangular face and joining it
to all three corners. We allow zero insertions. Each insertion
multiplies $P_G(x)$ by $\ph$. Thus for every $n\ge3$ the exact minimum is
\[
              L_n=x(x-1)(x-2)\,\ph^{n-3}.
\]
Consider a degree-five vertex in a triangulation $G$ without
separating triangles. Birkhoff's reduction \cite[pp.~89--90]{B30}
has a coefficient $(q-5)/5$, which becomes negative below five.
At $x$ we use a different reduction. We add
a second vertex adjacent to the first and to all five of its
neighbours. This destroys planarity, but deleting the colour class
of the new vertex restores it. The key identity
\eqref{eq:twin} expresses $P_G(x)$ in terms of five smaller planar
graphs and this one nonplanar graph, with all coefficients positive.

\paragraph{Conventions.}
A triangulation is a simple triangulation of the sphere, including
the triangle. A triangle is \emph{separating} if there are vertices
on both sides. Parallel edges may be suppressed. A loop makes
the chromatic polynomial zero. Write
\[
 (q)_k=\prod_{i=0}^{k-1}(q-i),\qquad
 R(G)=P_G(x)/L_n,\qquad t=\ph^{-1}.
\]
Here $n=|V(G)|\ge3$. We have $t=x-4$, $t^2=1-t$ and $1+t=\ph$.
Stacking preserves $R$.

\section{One extra colour}\label{sec:colour}
A graph is \emph{apex} here if deletion of a specified vertex leaves
a planar graph. The vertex need not be adjacent to every other vertex.

\begin{lemma}\label{lem:y}
Every loopless planar graph $G$ satisfies $P_G(y)>0$.
\end{lemma}
\begin{proof}
For a triangulation $T$ on $n$ vertices Tutte's golden identity
\cite{Tutte70} gives
\begin{equation}\label{eq:gold}
 P_T(y)=y\ph^{3n-10}P_T(z)^2 .
\end{equation}
If $P_T(z)=0$, its integer coefficients would also give a zero at
the conjugate $(3-\sqrt5)/2\in(0,1)$. On this interval a loopless
graph with $n$ vertices and $c$ components has sign $(-1)^{n-c}$.
Indeed the assertion holds for forests, and deletion and contraction
of a cycle edge give terms of the same sign after the subtraction.
One suppresses parallel edges before each step.

To pass to planar graphs, use the familiar completion argument
\cite[Lemma~2.6 and Theorem~3.2]{PT}. Complete a simple planar graph on $n\ge3$
vertices to a triangulation on the same vertices. For an edge $ab$ of
the completion missing from $G$,
\begin{equation}\label{eq:complete}
 P_G(q)=P_{G+ab}(q)+P_{G/(a=b)}(q).
\end{equation}
The identification is drawable along the added edge and makes no
loop. Induct on the order and then on the number of missing edges.
The cases of at most two vertices are immediate, with $P_\varnothing=1$.
\end{proof}

\begin{proposition}\label{prop:apex}
Every loopless planar graph and every loopless apex graph has positive
chromatic polynomial at $x$. If $F$ is loopless and $F-w$ is
planar, then
\[
 P_F(x)\ \ge\ xP_{F-w}(y),
\]
with equality precisely when $w$ is adjacent to every other vertex.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:shift} is the one-colour case of the classical
chromatic convolution \cite{Tutte67,Wiseman}. If we first choose
the colour of a specified vertex $w$ and then specify its entire
colour class, we get
\begin{equation}\label{eq:pointed}
 P_F(q)=q\!\!\sum_{\substack{I\in\ind(F)\\w\in I}}P_{F-I}(q-1).
\end{equation}
This identity again holds polynomially. If $F-w$ is planar, then every
$F-I$ in \eqref{eq:pointed} is planar. At $q=x$ all the summands
are strictly positive by Lemma~\ref{lem:y}. The term $I=\{w\}$
gives the lower bound. A second term occurs exactly when $w$ has
a non-neighbour other than itself. Equation~\eqref{eq:shift} gives
the assertion for planar graphs, including the empty graph.
\end{proof}

In particular, adjoining one vertex adjacent to all of $G$ gives the
join $K_1\vee G$ and
\begin{equation}\label{eq:join}
 P_{K_1\vee G}(q)=qP_G(q-1).
\end{equation}
Thus positivity on \emph{all} loopless apex graphs at a real $q>1$
is equivalent to positivity on all loopless planar graphs at $q-1$.
In view of the sign result proposed in \cite[Theorem~2]{Krushkal}, this
would make $x$ the unique such point in $(4,5)$ for apex graphs.
The join generally leaves the planar class. This observation puts no
such restriction on planar positivity, and none of our proofs requires
the sign result.

\paragraph{The dual identity and planarity.}
Fendley and Krushkal gave a proof of \eqref{eq:gold} in the chromatic
algebra \cite[Theorem~1]{FK}. Their companion paper
\cite[\S\S6--7]{FK2} describes the trace-preserving embedding
of the chromatic algebra into the Temperley--Lieb algebra.

For a planar cubic graph $K$ with $e$ edges the flow-polynomial
form of \eqref{eq:gold} is
\begin{equation}\label{eq:flow}
 F_K(\ph+2)=\ph^e F_K(\ph+1)^2 .
\end{equation}
Indeed $F_K(q)=P_{K^*}(q)/q$ for a connected plane graph, and
the flow polynomial multiplies over components.

Agol and Krushkal conjectured that \eqref{eq:flow} characterizes
planarity among bridgeless cubic graphs \cite[Conjecture~5.1]{AK16},
\cite[(1.4)]{AK19}. Their conjecture at the conjugate values
\cite[Conjecture~1.1]{AK19} asserts that $(-\ph)^e F_K(3-\ph)\ge F_K(2-\ph)^2$
for every such $K$, with equality precisely for planar $K$. Galois conjugation takes
this equality to \eqref{eq:flow}. Ulyanov
\cite[Theorem~1.1 and Corollary~1.2]{Ulyanov} proposes a proof
of the inequality and its equality case. We use only the planar identity.

\section{The five-ring comparison and the sharp bound}\label{sec:mean}
Let $T$ be a triangulation without a separating triangle.
For $|V(T)|\ge5$ the link of each vertex $v$ is an induced cycle. A chord would give a separating
triangle through $v$. Set $H=T-v$. When identifying two nonadjacent
vertices of $H$, we write $H/(a=c)$. For an existing edge $ac$, $T/ac$ denotes ordinary edge contraction.

\subsection{The degree-five step}
Suppose $v$ has five neighbours $a_0,\ldots,a_4$ in cyclic order.
With indices modulo five, let $d_i$ specify the equality
$a_i=a_{i+2}$. Put
\[
 U_i=H/d_i,\quad C(q)=\sum_{i=0}^4 P_{U_i}(q),\quad
 Z(q)=P_H(q).
\]
Each $U_i$ is loopless and planar, since the identification can be
drawn across the hole. Form $T^+$ by adding a new vertex $v'$
adjacent to $v$ and all five of its neighbours. Write $D(q)=P_{T^+}(q)$.
This graph has three more edges than a planar triangulation of
the same order. Deleting $v'$ recovers $T$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\foreach \p/\s in {0/0,1/4.48,2/8.96}{
\begin{scope}[shift={(\s,0)}]
\foreach \i in {0,...,4}{\coordinate (a\i) at (90-72*\i:1.12);}
\draw[edge] (a0)--(a1)--(a2)--(a3)--(a4)--cycle;
\ifnum\p=0
 \foreach \i in {0,...,4}{\draw[edge,draw=quiet] (a\i)--(0,0);}
 \node[circle,fill=white,draw=teal,text=teal,font=\scriptsize,inner sep=1.5pt] at (0,0){$v$};
\fi
\ifnum\p=1 \draw[ident] (a0)--(a2);\fi
\ifnum\p=2
 \coordinate (v) at (-.36,-.16);
 \coordinate (w) at (.36,-.16);
 \foreach \i in {0,...,4}{\draw[edge,draw=quiet] (a\i)--(v);}
 \foreach \i in {0,...,4}{\draw[edge,draw=redclay,preaction={draw=white,line width=2.45pt}] (a\i)--(w);}
 \draw[edge,draw=redclay] (v)--(w);
 \node[circle,draw=teal,text=teal,fill=white,font=\scriptsize,inner sep=1.4pt] at (v) {$v$};
 \node[circle,draw=redclay,text=redclay,fill=white,font=\scriptsize,inner sep=.82pt] at (w) {$v'$};
\fi
\foreach \i in {0,...,4}{\node[site] at (a\i){};\node[font=\small] at (90-72*\i:1.45) {$a_{\i}$};}
\end{scope}}
\foreach \s/\tagname in {0/T,4.48/U_0,8.96/T^+}{\node at (\s,-1.73) {$\tagname$};}
\end{tikzpicture}
\caption{The exterior of the pentagon is fixed. The dashed diagonal
identifies its endpoints. On the right $v'$ sees the entire rim
and $v$. Crossings do not represent vertices.}
\label{fig:fold}
\end{figure}

\begin{lemma}[Five-ring comparison]\label{lem:mean}
At $x=\ph+3$ one has
\begin{equation}\label{eq:twin}
 P_T(x)=\frac{\ph^2}{2\sqrt5}
       \left(\sum_{i=0}^4P_{U_i}(x)+P_{T^+}(x)\right).
\end{equation}
Consequently
\begin{equation}\label{eq:mean}
 R(T)>\frac{\sqrt5}{2}\cdot\frac15\sum_{i=0}^4 R(U_i).
\end{equation}
\end{lemma}
\begin{proof}
We use the noncrossing expansion underlying the Birkhoff--Lewis
equations \cite{BL,Jackson,Tutte91}. For an integer $q\ge5$, fix
a proper assignment of colours on the rim. Let $W$ count its
extensions to $H$. Expand each non-rim edge constraint as
$1-\1_{\{\text{ends equal}\}}$. After summation over interior colours,
each term prescribes equalities on the rim, with a signed power of
$q$ from components missing the rim. The partition into connected
components on the rim is noncrossing, since $H$ lies on one side of
the cycle. No part can contain consecutive sites. Thus no part has
three sites, and two disjoint pairs would cross. Writing $d_i$ also
for the indicator of the corresponding equality, we obtain
\begin{equation}\label{eq:pins}
               W=a\1+\sum_{i=0}^4 b_i d_i
\end{equation}
with polynomial coefficients $a,b_i$. The constant function $\1$
is the bare rim.

An assignment using $r$ colours has exactly $5-r$ equal diagonal
pairs, since every colour appears at most twice. It gives $q-r$
choices at $v$ and $(q-r)(q-r-1)$ choices at $v,v'$. In particular
\begin{equation}\label{eq:five1}
                   P_T(q)=(q-5)Z(q)+C(q).
\end{equation}
All four evaluations are linear in $W$. Each of the five functions
$d_i$, called pins, gives the same row by rotation. With $s=q-3$, the entries below are divided
by $(q)_3$.
\begin{equation}\label{eq:rows5}
\begin{array}{c@{\qquad}cccc}
\toprule
 W & Z & C & P_T & D\\
\midrule
 \1 & (s+2)^2+1 & 5(s+2) & s(s^2+2s+2) & s(s-1)(s^2+1)\\
 d_i & s+2 & s+4 & s(s+1) & s^2(s-1)\\
\bottomrule
\end{array}
\end{equation}
Indeed, for $r=5,4,3$ the numbers of partitions of the proper
pentagon into colour classes are $1,5,5$, respectively. A fixed
pin allows $0,1,2$ of them. Multiply by $(q)_r$ and then by
$1$, $5-r$, $q-r$ or $(q-r)(q-r-1)$ for the four columns.
Thus $(Z,C,P_T,D)$ is $(q)_3$ times the linear combination of the two
rows of \eqref{eq:rows5} with coefficients $a(q)$ and $\sum_i b_i(q)$,
respectively. Since $a$ and the $b_i$ in \eqref{eq:pins} are polynomials
in $q$, agreement at every integer $q\ge5$ proves the formula for all $q$.

At $s=\ph$, the $P_T$ column becomes $(3\ph^3,\ph^3)$ and
the sum of the $C,D$ columns becomes $(6y,2y)$.
Since $y=\sqrt5\,\ph$, this proves \eqref{eq:twin}.
For the sign of $D$, apply \eqref{eq:pointed} at $v'$.
With $N[v]$ denoting $v$ and its five neighbours we get
\begin{equation}\label{eq:remainder}
 P_{T^+}(x)=x\!\!\!\sum_{\substack{I\in\ind(T)\\ I\cap N[v]=\varnothing}}
 P_{T-I}(y)\ \ge\ xy\ph^{3n-10}P_T(z)^2>0 .
\end{equation}
Here we kept just $I=\varnothing$ and used \eqref{eq:gold}.
Since $|V(U_i)|=n-2$, dividing \eqref{eq:twin} by
$L_n=\ph^2 L_{n-2}$ gives \eqref{eq:mean}.
\end{proof}

For comparison, let $B_i=T/va_i$. A colouring of $H$ extends to $B_i$
exactly when the colour at $a_i$ occurs only once on the rim.
If the rim uses $r$ colours, there are $2r-5$ such sites.
Hence $\sum_i P_{B_i}=5Z-2C$.
Thus \eqref{eq:five1} gives Birkhoff's reduction \cite[p.~90]{B30}
\[
 5P_T(q)=(2q-5)C(q)+(q-5)\sum_i P_{B_i}(q).
\]
For real $q\ge5$ the inductive bounds \eqref{eq:BL} for $U_i$ and $B_i$
suffice since $(2q-5)+(q-5)(q-3)=(q-3)^2+1$. Below five the coefficient
of $\sum_i P_{B_i}$ is negative. At $x$, \eqref{eq:twin} gives a positive remainder.

\subsection{The degree-four step and proof of Theorem~\ref{th:sharp}}
For a vertex $v$ with induced link $a,b,c,d$ in order, write
\begin{equation}\label{eq:squaredata}
 H=T-v,\qquad A=H+ac,\qquad U=H/(a=c),\qquad V=H/(b=d).
\end{equation}
Thus $A$ is a triangulation and $U=A/ac$. Counting equal opposite
pairs as before gives
\[
 P_T=(q-4)P_H+P_U+P_V,\qquad P_H=P_A+P_U .
\]
After normalization this becomes
\begin{equation}\label{eq:square}
 R(T)=t^2R(A)+tR(U)+t^2R(V).
\end{equation}
The coefficients add up to $1+t^2$. In particular this step gives
a strict gain over any positive common lower bound.

If $T$ splits along a separating triangle into triangulations
$T_1,T_2$, fixing its colours gives
\begin{equation}\label{eq:glue}
 P_T(q)=\frac{P_{T_1}(q)P_{T_2}(q)}{(q)_3},
 \qquad R(T)=R(T_1)R(T_2).
\end{equation}
\pagebreak[3]

\begin{lemma}\label{lem:stack}
A stacked triangulation can be built starting at any prescribed face.
\end{lemma}
\begin{proof}
The claim is immediate for a triangle. Otherwise form a tree of
tetrahedra by joining each new tetrahedron to the one supplying its
attaching face. Every edge belongs to a tetrahedron, and the nodes
containing any given vertex form a connected subtree.

Root the tree at the tetrahedron containing the prescribed face.
Insert its fourth vertex in that face and visit parents before children.
Across any tree edge the two sides meet exactly in the shared
triangle, by connectedness. Thus each child adds a vertex whose
earlier neighbours are precisely the three corners of this triangle.
The triangle is still a face, since distinct neighbours of the parent
use distinct faces.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
We prove $R(G)\ge1$ and characterize equality by induction on $n$.
By \eqref{eq:complete} and Proposition~\ref{prop:apex}, each edge
added in completing $G$ to a triangulation strictly decreases $P_G(x)$.
It therefore suffices to consider triangulations $T$.
For $n=3,4$ these are stacked and $R(T)=1$.

At a separating triangle, \eqref{eq:glue} and induction give
$R(T)=R(T_1)R(T_2)\ge1$. Equality forces both pieces to be stacked.
By Lemma~\ref{lem:stack} we can then build one on the common face
of the other, so $T$ is stacked.

If $n\ge5$ and there is no separating triangle, a degree-three
vertex is impossible. Euler's formula gives a vertex of degree four
or five. All the graphs on the right of \eqref{eq:square} or
\eqref{eq:mean} are smaller planar graphs, so their normalized
values are at least one. At degree four we get $R(T)\ge1+t^2>1$,
and at degree five $R(T)>\sqrt5/2>1$. Conversely, every stacking
preserves $R$, so every stacked triangulation attains equality.
\end{proof}

\begin{corollary}[Stability]\label{cor:stability}
For a simple planar graph $G$ on $n\ge3$ vertices, let $\tau(G)$
be the minimum number of vertices whose deletion leaves a graph of
treewidth at most three. Then $R(G)\ge(5/4)^{\tau(G)/4}$, with equality
precisely for stacked triangulations.
\end{corollary}
\begin{proof}
Put $\alpha=(5/4)^{1/4}$, so $\alpha^2=\sqrt5/2$.
A tree decomposition of width at most three consists of bags of at
most four vertices covering all vertices and edges, indexed by a tree
so that the bags containing any vertex form a connected subtree.
The tetrahedra in Lemma~\ref{lem:stack} give such bags for a stacked
triangulation, with a single bag for a triangle.

Repeat the induction with $R(G)\ge\alpha^{\tau(G)}$.
Adding edges cannot decrease $\tau$. At a separating triangle,
$\tau(T)\le\tau(T_1)+\tau(T_2)$. Delete the union of the two deletion
sets. The surviving common clique lies in a bag on each side by the
Helly property of subtrees. Join these bags, or any two bags if the
clique is empty, omitting an empty side.

Each smaller graph $J$ in \eqref{eq:mean} or \eqref{eq:square}
contains $T$ with at most two vertices deleted. Delete $v$ and,
for an identification, one of the vertices identified, mapping the
other to the merged vertex. Thus $\tau(J)\ge\tau(T)-2$, so
$R(J)\ge\alpha^{\tau(T)-2}$ by induction. Since $1+t^2>\alpha^2$,
both reductions give $R(T)>\alpha^{\tau(T)}$. Equality follows as
in Theorem~\ref{th:sharp}.
\end{proof}

Thus $R(G)\le M$ implies $\tau(G)\le4\log M/\log(5/4)$.
We make no claim that the base $(5/4)^{1/4}$ is optimal.

\paragraph{Provenance.}
Vyacheslav Krushkal directed this project. The research and writing
were carried out in a series of conversations with ChatGPT (Astra 6.3).

\pdfbookmark[1]{References}{sources}

\end{document}